\documentclass[11pt]{article}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Worst-case rates for two-block cyclic coordinate descent under an initial distance bound},
  pdfauthor={Yiheng Fang}
}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\Wq}{W_K^{\mathrm{quad}}}
\DeclareMathOperator{\Span}{span}
\allowdisplaybreaks[1]

\title{Worst-case rates for two-block cyclic coordinate descent under an initial distance bound}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We study the worst-case objective error $W_K$ after $K$ cycles of two-block
cyclic coordinate descent with unit steps. The objective is convex and
differentiable, each partial gradient is $1$-Lipschitz in its own block,
and the starting point lies within unit distance of a minimizer.
We prove that $K W_K\to+\infty$. More precisely, for $K\ge 2^{50}$,
\[
 \frac{\lfloor\log_2 K\rfloor}{2.5\times 10^{12}K}
 \le W_K\le 5\exp(1)K^{-2\sqrt{2}/3}.
\]
The lower bound uses $\lfloor\log_2 K\rfloor+1$ coordinates per block
and holds even for objectives with bounded sublevel sets and a unique
minimizer. The construction combines displacements on different time
scales in a common direction. A two-step Lyapunov inequality gives the
upper bound for every $K\ge1$. For convex quadratics we obtain the exact
supremum $(1-1/(2K))^{2K-1}/(4K)$, attained with scalar blocks.
The asymptotic order for general objectives remains open.
\end{abstract}


\section{Introduction}

How much does a bound on the initial distance to a minimizer tell us
about the error of cyclic coordinate descent? Classical convergence
bounds for smooth convex objectives give an $O(1/K)$ rate after $K$
cycles, with a constant depending on the radius of an initial sublevel
set \cite{beck2013}. Each block step decreases the objective, so this
radius controls the distance to a minimizer throughout the run.
Replacing the radius by the initial distance would give a guarantee
even when the sublevel set is unbounded. We show that this replacement
fails already for two blocks. In fact, the worst-case error multiplied
by the number of cycles tends to infinity.

\subsection{Problem and results}

Let $X$ and $Y$ be finite-dimensional real Euclidean spaces. We equip
their product with the norm $\norm{z}^2=\norm{x}^2+\norm{y}^2$ for
$z=(x,y)$. Let $f:X\times Y\to\R$ be differentiable and convex, with
a minimizer $z_*$. Assume that for all $x,x'\in X$ and $y,y'\in Y$,
\begin{equation}\label{eq:slices}
\begin{aligned}
 \norm{\nabla_x f(x,y)-\nabla_x f(x',y)}&\le \norm{x-x'},\\
 \norm{\nabla_y f(x,y)-\nabla_y f(x,y')}&\le \norm{y-y'}.
\end{aligned}
\end{equation}
Starting from $\norm{z_0-z_*}\le1$, we perform the cycles
\begin{equation}\label{eq:method}
\begin{aligned}
 x_{k+1}&=x_k-\nabla_x f(x_k,y_k),\\
 y_{k+1}&=y_k-\nabla_y f(x_{k+1},y_k)
 \qquad (k\ge0).
\end{aligned}
\end{equation}
Write $z_k=(x_k,y_k)$. For every integer $K\ge1$, define
\[
 W_K=\sup\bigl\{f(z_K)-f(z_*)\bigr\},
\]
where the supremum ranges over all the preceding choices, including
the spaces, the objective, the minimizer and the starting point.
In particular, the dimensions and the objective may depend on $K$.
We impose no bound on sublevel sets or on subsequent iterates.
Write $\Wq$ for the same supremum restricted to convex quadratics.

\begin{theorem}\label{thm:main}
For every integer $K\ge 2^{50}$,
\begin{equation}\label{eq:main}
 \frac{\lfloor\log_2 K\rfloor}{2.5\times 10^{12}K}
 \ \le\ W_K\ \le\ 5\exp(1)K^{-2\sqrt{2}/3}.
\end{equation}
The upper bound holds for every $K\ge1$. In particular,
\[
 \lim_{K\to\infty}K W_K=+\infty.
\]
\end{theorem}

This refutes the conjecture that $\lim_{K\to\infty}K W_K=1/2$.
The lower bound in \eqref{eq:main} holds along the full sequence of
sufficiently large horizons. Since the supremum is taken separately
at each horizon, the theorem makes no claim of divergence for a
single fixed objective and starting point.

\begin{theorem}\label{thm:quad}
For every integer $K\ge1$,
\begin{equation}\label{eq:quad}
 \Wq=\frac{1}{4K}\left(1-\frac{1}{2K}\right)^{2K-1}
 \sim\frac{1}{4\exp(1)K}.
\end{equation}
Scalar blocks suffice for equality. Consequently $W_K/\Wq\to+\infty$.
\end{theorem}

\subsection{Relation to previous bounds}

Kamri, Hendrickx and Glineur \cite{kamri2023} distinguish two distance
assumptions in their performance estimation framework. Setting ALL
controls distances at cycle iterates, whereas Setting INIT bounds the
initial distance to a minimizer. Our normalization is Setting INIT with
unit radius and unit block smoothness constants. Kamri, Glineur,
Hendrickx and Necoara \cite[Section~4.2, Figure~2]{kamri2025} fit a line
to the reciprocals of numerical upper bounds for finitely many horizons
in Setting INIT. The fit suggests an $O(1/K)$ rate.
Theorem~\ref{thm:main} rules out this extrapolation. Its lower bound
has a small constant and is consistent with the finite-horizon estimates.

The comparison with full gradient descent in
\cite[Theorem~3.2]{kamri2025} gives $W_K\ge 1/(4K+1)$.
A scalar example illustrates the comparison. Set $a=1/(4K+1)$ and
\[
 \phi(t)=
 \begin{cases}
 t^2/2,& |t|\le a,\\
 a|t|-a^2/2,& |t|>a .
 \end{cases}
\]
The derivative is the projection onto $[-a,a]$. Thus
$f(x,y)=2\phi((x+y)/\sqrt{2})$ satisfies \eqref{eq:slices} and is
convex with a minimum at the origin. From $x_0=y_0=1/\sqrt{2}$, each
block step replaces $t=(x+y)/\sqrt{2}$ by $t-\phi'(t)$. Since
$1-2Ka\ge a$, all $2K$ steps subtract $a$, giving final error
$2\phi(1-2Ka)=a$.

The quadratic case is related to alternating orthogonal projections.
In their analysis of forgetting in linear regression, Evron et al.\
\cite[Lemma~9 and Theorem~10]{evron2022} obtain the same extremal
factor $\tfrac12 s^{2K-1}(1-s)$ for two projections, where $s$ is the
squared cosine of a principal angle. For a general admissible quadratic,
each block step acts on the residual by a positive semidefinite
contraction. Section~\ref{sec:quad} proves that allowing these more
general factors leaves the maximum unchanged.

\subsection{How the lower and upper bounds arise}

The projection example suggests a way to prescribe decay on different
time scales. In Section~\ref{sec:lower} we use $n=\lfloor\log_2 K\rfloor$
orthogonal planes. In plane $i$ the unperturbed iteration produces a
term of size $2^{-i}$ for about $2^i$ cycles. A convex perturbation
makes each plane contribute to the difference between the two blocks
along one common direction. The main estimate shows that the
contributions have a consistent sign in aggregate, even though the
planes interact. Before normalization the displacement grows
at least linearly with $n$, while the initial distance is $\sqrt n$.
A weak penalty on this displacement gives the extra factor $n$ in
the normalized objective error.

For the upper bound, Section~\ref{sec:upper} pairs successive block
steps. This pairing allows the two inner products in the change of a
Lyapunov function to be estimated using a single squared distance.
A time-dependent weight on the objective then gives the exponent
$2\sqrt{2}/3$ without an a priori radius bound.
Section~\ref{sec:discussion} discusses the gap between the bounds and
the role of dimension.

\section{The exact quadratic worst case}\label{sec:quad}

\begin{proof}[Proof of Theorem~\ref{thm:quad}]
Translate a minimizer to the origin and subtract the minimum.
The linear term vanishes. Taking the positive square root of the
Hessian and denoting its two block columns by $U,V$ gives
\[
 f(x,y)=\tfrac12\norm{Ux+Vy}^2.
\]
The block Hessians $U^*U$ and $V^*V$ are bounded above by the identity
by \eqref{eq:slices}. Thus $\norm{U},\norm{V}\le1$, where we use the
operator norm for linear maps. Put
\[
 T=[\,U\ \ V\,],\qquad P=I-UU^*,\qquad Q=I-VV^* .
\]
Both $P$ and $Q$ are positive semidefinite contractions. At an $x$
step the residual $w=Ux+Vy$ becomes $w-UU^*w=Pw$. The following
$y$ step gives $QPw$. Hence the final residual is $Cz_0$, where
\[
 C=(QP)^K T=QP^{1/2}S^{K-1}P^{1/2}T,\qquad
 S=P^{1/2}QP^{1/2}.
\]
We have $0\preceq S\preceq I$. The link between the initial residual
and the two contractions is the identity $TT^*=2I-P-Q$. It yields
\begin{equation}\label{eq:initialop}
 P^{1/2}TT^*P^{1/2}=2P-P^2-S=I-S-(I-P)^2\preceq I-S .
\end{equation}
Multiplying \eqref{eq:initialop} on the left by $QP^{1/2}S^{K-1}$
and on the right by its adjoint gives $CC^*\preceq DD^*$ for
\[
 D=QP^{1/2}S^{K-1}(I-S)^{1/2}.
\]
Now $Q^2\preceq Q$ implies $P^{1/2}Q^2P^{1/2}\preceq S$, so
\[
 D^*D\preceq (I-S)^{1/2}S^{K-1}S S^{K-1}(I-S)^{1/2}
 = S^{2K-1}(I-S).
\]
Only functions of $S$ have been commuted here. Diagonalizing $S$ gives
\[
 f(z_K)\le \tfrac12\norm{C}^2\le\tfrac12\norm{D}^2
 \le \tfrac12\max_{0\le s\le1}s^{2K-1}(1-s).
\]
The derivative on $(0,1)$ has the sign of $2K-1-2Ks$, giving the
maximizer $s=1-1/(2K)$.

For this $s$, take $X=Y=\R$, $z_0=(0,1)$ and
\[
 U=(1,0)^\top,\qquad V=(\sqrt{s},\sqrt{1-s})^\top.
\]
The initial residual is $V$, and $PV$ has norm $\sqrt{1-s}$. The
remaining $2K-1$ projections alternate between the lines with unit
directions $(-\sqrt{1-s},\sqrt{s})^\top$ and $(0,1)^\top$.
Their inner product is $\sqrt{s}$, so each projection multiplies
the norm by $\sqrt{s}$. This gives equality. The exponential limit
yields \eqref{eq:quad}, and Theorem~\ref{thm:main} gives the ratio
claim.
\end{proof}

\section{A lower bound from several time scales}\label{sec:lower}

We keep the number of planes $n$ free to make the dimension dependence
explicit. Throughout this section fix
\begin{equation}\label{eq:parameters}
 M=10^4,\qquad K\ge2^{50},\qquad 1\le n\le\lfloor\log_2 K\rfloor,
\end{equation}
where $K,n$ are integers. We first construct an objective and a
starting point of squared norm $n$. We rescale them at the end of
the proof.

\subsection{The block spaces and a smooth convex function}

In a Euclidean space $\mathcal H$ with orthonormal basis
$e,q_1,t_1,\ldots,q_n,t_n$, set
\[
 u_i=2^{-i},\qquad \theta_i=\sqrt{u_i},\qquad
 \rho_i=\sqrt{1-u_i},\qquad p_i=\rho_i q_i+\theta_i t_i
 \quad (1\le i\le n).
\]
Write $\mathcal H_i=\Span\{q_i,t_i\}$. Define the two block spaces
and their orthogonal projections $A,B$ by
\[
 X=\Span\{p_1,\ldots,p_n\}^\perp,\quad A=\operatorname{proj}_X,
 \qquad
 Y=\Span\{q_1,\ldots,q_n\}^\perp,\quad B=\operatorname{proj}_Y.
\]
Both spaces have dimension $n+1$. The variables $x$ and $y$ are
independent in $X\times Y$, although both spaces contain $e$.
For the objective $\norm{x+y}^2/2$, the two steps act on $x+y$ by
$I-A$ and $I-B$, respectively. In $\mathcal H_i$ these project onto
the lines spanned by $p_i$ and $q_i$, producing the factor
$\rho_i^2=1-u_i$ per cycle after the first projection onto $q_i$.
We next modify this objective to induce motion along $e$.

Put $u=(u_1,\ldots,u_n)$ and define
\[
 r_i=\theta_i q_i-2t_i-e,\qquad
 R\lambda=\sum_{i=1}^n\lambda_i r_i,\qquad
 \mathcal B=\prod_{i=1}^n[0,u_i/M].
\]
For $w\in\mathcal H$ let
\begin{equation}\label{eq:envelope}
 F(w)=\min_{\lambda\in\mathcal B}
 \left\{\tfrac12\norm{w-R\lambda}^2+\tfrac M2\norm{\lambda}^2
                    +\tfrac18\ip{u}{\lambda}\right\}.
\end{equation}
The box is compact and the objective in $\lambda$ is strictly convex,
so the minimizer $\lambda(w)$ exists and is unique. Write
\[
 S(w)=\sum_{i=1}^n\lambda_i(w),\qquad g(w)=w-R\lambda(w).
\]
The common component of $R\lambda(w)$ along $e$ is $-S(w)$.

\begin{lemma}\label{lem:envelope}
The function $F$ is convex and nonnegative, with $F(0)=0$ and
$1$-Lipschitz gradient $\nabla F=g$. With $[s]_+=\max\{s,0\}$, we have
\begin{equation}\label{eq:box}
 \lambda_i(w)=\min\left\{\frac{u_i}{M},
   \frac{[\ip{r_i}{w}-u_i/8-S(w)]_+}{M+4+u_i}\right\}.
\end{equation}
\end{lemma}

\begin{proof}
Joint convexity in $(w,\lambda)$ and feasibility of convex combinations
of minimizers give convexity. Nonnegativity and the value at zero
follow from \eqref{eq:envelope}. The first-order condition is
\[
 \ip{-R^*g(w)+M\lambda(w)+u/8}{\mu-\lambda(w)}\ge0
 \qquad(\mu\in\mathcal B).
\]
Test at $w$ with $\lambda(v)$ and at $v$ with $\lambda(w)$. Adding
and using $R(\lambda(w)-\lambda(v))=w-v-g(w)+g(v)$ gives
\[
 \ip{g(w)-g(v)}{w-v}
 \ge \norm{g(w)-g(v)}^2+M\norm{\lambda(w)-\lambda(v)}^2.
\]
In particular $g$ is $1$-Lipschitz. Testing \eqref{eq:envelope} at
$v$ with $\lambda(w)$ gives
\[
 F(v)\le F(w)+\ip{g(w)}{v-w}+\tfrac12\norm{v-w}^2.
\]
Exchanging $v,w$ and using the Lipschitz bound gives the corresponding
lower estimate with remainder $-\tfrac32\norm{v-w}^2$. Thus $\nabla F=g$.
Finally $R^*R=\operatorname{diag}(4+u_i)+\mathbf 1\mathbf 1^\top$,
where $\mathbf 1$ is the vector of ones. The $i$th component in the
first-order condition is therefore
$(M+4+u_i)\lambda_i(w)+S(w)+u_i/8-\ip{r_i}{w}$.
Its sign at the two endpoints and its vanishing in the interior
give \eqref{eq:box}.
\end{proof}

The following bounds let us estimate $S(w)$ using a common error in
all planes, or using the contribution of a single plane.

\begin{lemma}\label{lem:interference}
If $\ip{r_i}{w}\le a_i+D$ for all $i$, with $a_i,D\ge0$, then
\begin{equation}\label{eq:common}
 M S(w)\le \sum_{i=1}^n a_i+16D.
\end{equation}
For each $i$ and every $w$,
\begin{equation}\label{eq:single}
 (M+6)S(w)\ge\min\{u_i,[\ip{r_i}{w}-u_i/8]_+\}.
\end{equation}
\end{lemma}

\begin{proof}
By \eqref{eq:box} and $S(w)\ge0$,
\[
 M\lambda_i(w)\le a_i+\min\{u_i,[D-u_i/8]_+\}.
\]
Only indices with $u_i<8D$ contribute to the second term.
Their $u_i$ sum to at most $16D$ by geometric summation.
For \eqref{eq:single}, if $\lambda_i(w)=u_i/M$ then $MS(w)\ge u_i$.
Otherwise \eqref{eq:box} implies
\[
 [\ip{r_i}{w}-u_i/8]_+\le (M+4+u_i)\lambda_i(w)+S(w)
 \le (M+6)S(w).\qedhere
\]
\end{proof}

\subsection{The penalty and the perturbed projection steps}

For $v\in\mathcal H$ write $v_e=\ip{e}{v}$. To measure the displacement
in $(y-x)_e$ while controlling its effect on the iteration, set
\[
 \eta=\frac1K,\qquad \delta=\frac{n}{1000MK},\qquad
 h(s)=\max_{|v|\le\delta}\left\{vs-\frac{v^2}{2\eta}\right\}.
\]
The maximizer is $\min\{\delta,\max\{-\delta,\eta s\}\}$. Substitution
gives a differentiable convex function with
\[
 h(0)=0,\qquad h\ge0,\qquad
 h'(s)=\min\{\delta,\max\{-\delta,\eta s\}\}.
\]
In particular $h'$ is $\eta$-Lipschitz and bounded by $\delta$ in
absolute value. Our objective and starting point are
\begin{equation}\label{eq:example}
 f(x,y)=(1-\eta)F(x+y)+h((y-x)_e),\qquad
 x_0=0,\qquad y_0=\sum_{i=1}^n t_i.
\end{equation}
This objective is convex and differentiable, with minimum zero at
the origin. The partial gradients are
\begin{align*}
 \nabla_x f(x,y)&=(1-\eta)Ag(x+y)-h'((y-x)_e)e,\\
 \nabla_y f(x,y)&=(1-\eta)Bg(x+y)+h'((y-x)_e)e.
\end{align*}
By Lemma~\ref{lem:envelope} and the bound on the Lipschitz constant
of $h'$, each satisfies \eqref{eq:slices}. Initially
$\ip{r_i}{y_0}=-2$ for all $i$, so $\lambda(y_0)=0$ and
$f(z_0)=(1-\eta)n/2$.

Let $w_k^x=x_k+y_k$ for $0\le k\le K$ and
$w_k^y=x_{k+1}+y_k$ for $0\le k<K$. For $a\in\{x,y\}$ write
$\lambda_k^a=\lambda(w_k^a)$, $\lambda_{ki}^a=(\lambda_k^a)_i$ and
$S_k^a=S(w_k^a)$. Define the steps $d_k^x=x_k-x_{k+1}$ and
$d_k^y=y_k-y_{k+1}$. Substituting the gradients into \eqref{eq:method}
gives the exact updates
\begin{equation}\label{eq:updates}
\begin{aligned}
 w_k^y&=(I-A)w_k^x+AR\lambda_k^x+E_k^x,\\
 w_{k+1}^x&=(I-B)w_k^y+BR\lambda_k^y+E_k^y ,
\end{aligned}
\end{equation}
where
\begin{align*}
 E_k^x&=Ag(w_k^x)-d_k^x
       =\frac{\eta d_k^x+h'((y_k-x_k)_e)e}{1-\eta}\in X,\\
 E_k^y&=Bg(w_k^y)-d_k^y
       =\frac{\eta d_k^y-h'((y_k-x_{k+1})_e)e}{1-\eta}\in Y.
\end{align*}
For $E\in\mathcal H$, denote its projection onto $\mathcal H_i$ by
$E_i$. We will control the total error
\[
 H=\sum_{k=0}^{K-1}\sum_{a\in\{x,y\}}
 \left(|(E_k^a)_e|+\sum_{i=1}^n\norm{(E_k^a)_i}\right).
\]

\begin{lemma}\label{lem:error}
Under \eqref{eq:parameters},
\begin{equation}\label{eq:H}
 H\le\frac{\eta\sqrt{2K(n+1)n}+2K\delta}{1-\eta}
   \le \frac{3n}{1000M}.
\end{equation}
\end{lemma}

\begin{proof}
For any differentiable function $\psi$ with $1$-Lipschitz gradient,
integration on the segment from $u$ to $v$ gives
\begin{equation}\label{eq:model}
 \psi(v)\le\psi(u)+\ip{\nabla\psi(u)}{v-u}+\tfrac12\norm{v-u}^2,
\end{equation}
since the remainder is at most $\int_0^1 t\norm{v-u}^2\,dt$.
Thus a unit gradient step decreases $\psi$ by at least half the
squared gradient norm. Applying this on each block slice gives
\[
 \sum_{k=0}^{K-1}\sum_{a\in\{x,y\}}\norm{d_k^a}^2
 \le 2(f(z_0)-f(z_K))\le n .
\]
For each $d_k^a$, the sum of its component norms is at most
$\sqrt{n+1}\norm{d_k^a}$ by orthogonality. Cauchy--Schwarz over the
$2K$ steps and $|h'|\le\delta$ now give the first bound in \eqref{eq:H}.
For the second, the first numerator term is at most $2n/\sqrt K$,
with $2/\sqrt K\le2^{-24}$. The other term is $2n/(1000M)$ and
$1-\eta\ge1-2^{-50}$, which gives the claim for $M=10^4$.
\end{proof}

\subsection{Comparison with the unperturbed iteration}

We track two scalar components in each plane. For $0\le k<K$ put
\[
 b_{ki}=\theta_i\ip{p_i}{w_k^y},\qquad
 \xi_{k+1,i}=\theta_i\ip{q_i}{w_{k+1}^x}.
\]
An $x$ step leaves the $p_i$ component unchanged and a $y$ step
leaves the $q_i$ component unchanged. With $m_i=2-\rho_i$ we have
\[
 \ip{r_i}{p_i}=-m_i\theta_i,\quad
 \ip{r_i}{q_i}=\theta_i,\quad
 \ip{q_i}{Ar_i}=(1+\rho_i m_i)\theta_i,\quad
 \ip{p_i}{Br_i}=-2\theta_i .
\]
Taking the $q_i$ component of the first line of \eqref{eq:updates}
and the $p_i$ component of the second therefore gives
\begin{equation}\label{eq:rec}
\begin{aligned}
 b_{0i}&=u_i,\\
 \xi_{k+1,i}&=\rho_i b_{ki}+(1+\rho_i m_i)u_i\lambda_{ki}^x
                      +\theta_i\ip{q_i}{E_k^x},\\
 b_{k+1,i}&=\rho_i \xi_{k+1,i}-2u_i\lambda_{ki}^y
                      +\theta_i\ip{p_i}{E_k^y}.
\end{aligned}
\end{equation}
We use the last line only when $k+1<K$. The initial value
follows from $\theta_i\ip{p_i}{y_0}=u_i$. Since $E_k^x\in X$,
$E_k^y\in Y$ and $\norm{Aq_i}=\norm{Bp_i}=\theta_i$, we also have
\[
 |\theta_i\ip{q_i}{E_k^x}|\le u_i\norm{(E_k^x)_i},\qquad
 |\theta_i\ip{p_i}{E_k^y}|\le u_i\norm{(E_k^y)_i}.
\]

Dropping the terms involving $\lambda$ and $E$ in \eqref{eq:rec} gives
\[
 \bar b_{ki}=u_i(1-u_i)^k,\qquad \bar\xi_{k+1,i}=\rho_i\bar b_{ki}.
\]
Define
\begin{align*}
 L_x&=\sum_{k=0}^{K-1}S_k^x,\qquad
 L_y=\sum_{k=0}^{K-1}S_k^y,\qquad L=L_x+L_y,\\
 D_b&=\sum_{k=0}^{K-1}\sum_{i=1}^n|b_{ki}-\bar b_{ki}|,\qquad
 D_\xi=\sum_{k=1}^{K}\sum_{i=1}^n|\xi_{ki}-\bar\xi_{ki}|.
\end{align*}

\begin{lemma}\label{lem:comparison}
The cumulative deviations satisfy
\begin{equation}\label{eq:deviation}
 D_b\le 2L+H,\qquad D_\xi\le 2L+H.
\end{equation}
\end{lemma}

\begin{proof}
Fix $i$ and interleave the components in the order
$b_{0i},\xi_{1i},b_{1i},\xi_{2i},\ldots,b_{K-1,i},\xi_{Ki}$.
Each additive term in \eqref{eq:rec} is multiplied by $\rho_i$ at
every subsequent position. Its total absolute contribution to either
subsequence is at most its magnitude times
$\sum_{\ell\ge0}\rho_i^{2\ell}=1/u_i$, since the first coefficient
in either subsequence is at most one. The additive terms all carry
a factor $u_i$ in their bounds. Using
$1+\rho_i m_i=2-(1-\rho_i)^2\le2$ and summing over the planes and
steps proves \eqref{eq:deviation}.
\end{proof}

\subsection{Accumulation in the common direction}

The leading terms in the inputs to \eqref{eq:box} have opposite signs
at the two steps. Lemma~\ref{lem:comparison} controls the deviations
of the plane coordinates by $2L+H$. We now use
Lemma~\ref{lem:interference} to bound $L$ itself. For $1\le k<K$,
\begin{equation}\label{eq:inputx}
 \ip{r_i}{w_k^x}
 =\xi_{ki}+4\lambda_{k-1,i}^y+S_{k-1}^y+\ip{r_i}{E_{k-1}^y},
\end{equation}
and for $0\le k<K$,
\begin{equation}\label{eq:inputy}
 \ip{r_i}{w_k^y}
 =-m_i b_{ki}+\gamma_i\lambda_{ki}^x+S_k^x+\ip{r_i}{E_k^x},
\end{equation}
where $\gamma_i=\norm{A(\theta_i q_i-2t_i)}^2\le5$.
Indeed, $I-B$ keeps precisely the $q_i$ components and
$Br_j=-2t_j-e$, giving \eqref{eq:inputx} from \eqref{eq:updates}.
Similarly, $I-A$ keeps the $p_i$ components and $Ar_j$ has a
component in $\mathcal H_j$ and a common component $-e$.
Thus $\ip{Ar_i}{Ar_j}=1$ for $j\ne i$ and
$\ip{Ar_i}{Ar_i}=1+\gamma_i$, giving \eqref{eq:inputy}.

\begin{lemma}\label{lem:totals}
The sums of the coefficients at the two steps satisfy
\begin{equation}\label{eq:totals}
 L\le \frac{2n}{M},\qquad L_y\le\frac{6n}{1000M},\qquad
 L_x\ge\frac{n}{25M}.
\end{equation}
\end{lemma}

\begin{proof}
We first bound $L$ and $L_y$ from above. Since $\norm{r_i}<3$, we
can apply \eqref{eq:common} to \eqref{eq:inputx} with
\[
 a_i=|\xi_{ki}|+4\lambda_{k-1,i}^y,\qquad
 D=S_{k-1}^y+3\norm{E_{k-1}^y}.
\]
Using $S_0^x=0$ and $\sum_{k\ge1}\bar\xi_{ki}=\rho_i\le1$, we obtain
\begin{equation}\label{eq:sumx}
 ML_x\le n+D_\xi+20L_y+48\sum_{k=0}^{K-1}\norm{E_k^y}.
\end{equation}
For \eqref{eq:inputy}, the term $-m_i\bar b_{ki}$ is nonpositive.
Since $1\le m_i\le2$, take
\[
 a_i=2|b_{ki}-\bar b_{ki}|+5\lambda_{ki}^x,\qquad
 D=S_k^x+3\norm{E_k^x}.
\]
Now \eqref{eq:common} gives
\begin{equation}\label{eq:sumy}
 ML_y\le 2D_b+21L_x+48\sum_{k=0}^{K-1}\norm{E_k^x}.
\end{equation}
Adding \eqref{eq:sumx} and \eqref{eq:sumy}, using
$D_\xi+2D_b\le6L+3H$ from \eqref{eq:deviation} and
$\sum_{k,a}\norm{E_k^a}\le H$, yields
\[
 (M-27)L\le n+51H .
\]
Using \eqref{eq:deviation} in \eqref{eq:sumy} alone gives
$ML_y\le 4L+21L_x+50H\le25L+50H$. With \eqref{eq:H} and $M=10^4$,
these estimates give the first two bounds in \eqref{eq:totals}.

To bound $L_x$ from below, assign to plane $i$ the integer times
\[
 I_i=\{k\in\mathbb Z:2^{i-2}<k\le2^{i-1}\}.
\]
These sets are disjoint and lie in $\{1,\ldots,K-1\}$ because
$2^{n-1}\le K/2$. Each contains at least $1/(4u_i)$ integers,
including $I_1=\{1\}$. For $k\in I_i$, Bernoulli's inequality gives
\[
 \bar\xi_{ki}=\rho_i u_i(1-u_i)^{k-1}
 \ge \rho_i u_i(1-(k-1)u_i)\ge \frac{u_i}{2\sqrt{2}}.
\]
Hence the nondecreasing $1$-Lipschitz function
$\chi_i(t)=\min\{u_i,[t-u_i/8]_+\}$ satisfies
$\chi_i(\bar\xi_{ki})\ge u_i/5$. The two coefficient terms in
\eqref{eq:inputx} are nonnegative. It follows from \eqref{eq:single}
that for $k\in I_i$,
\[
 (M+6)S_k^x\ge\chi_i(\ip{r_i}{w_k^x})
 \ge u_i/5-|\xi_{ki}-\bar\xi_{ki}|-3\norm{E_{k-1}^y}.
\]
Disjointness ensures that each $S_k^x$ and each error norm occur
at most once in the sum over all these times. We conclude that
\begin{align*}
 (M+6)L_x&\ge n/20-D_\xi-3H\\
          &\ge n/20-2L-4H\\
          &\ge n\left(\frac1{20}-\frac4M-\frac{12}{1000M}\right)
           \ge \frac{(M+6)n}{25M}.
\end{align*}
This proves the last bound.
\end{proof}

We can now calculate the displacement. As $Ae=Be=e$,
\eqref{eq:updates} gives
\[
 (w_k^y)_e=-S_k^x+(E_k^x)_e,\qquad
 (w_{k+1}^x)_e=-S_k^y+(E_k^y)_e.
\]
Write $s_k=(y_k-x_k)_e$. The two increments in the sum $x+y$ come
from different blocks, so their difference gives
\[
 s_{k+1}-s_k=(w_{k+1}^x)_e-2(w_k^y)_e+(w_k^x)_e .
\]
Since $s_0=(w_0^x)_e=0$, summation yields
\begin{align*}
 s_K={}&2L_x-2L_y+S_{K-1}^y\\
 &-2\sum_{k=0}^{K-1}(E_k^x)_e
   +2\sum_{k=0}^{K-2}(E_k^y)_e+(E_{K-1}^y)_e .
\end{align*}
The endpoint term $S_{K-1}^y$ is nonnegative. Lemmas~\ref{lem:error}
and~\ref{lem:totals} give
\begin{equation}\label{eq:displacement}
 s_K\ge 2L_x-2L_y-2H
 \ge \left(\frac{2}{25}-\frac{12}{1000}-\frac{6}{1000}\right)
       \frac nM\ge \frac{n}{20M}.
\end{equation}

\subsection{Normalization and geometry of the examples}

\begin{proposition}\label{prop:lower}
For every $K,n$ satisfying \eqref{eq:parameters}, there is an
admissible instance with both block dimensions $n+1$, a unique
minimizer and bounded sublevel sets, such that
\[
 f(z_K)-f(z_*)\ge \frac{n}{25000M^2K},
 \qquad \norm{z_K-z_*}\ge\frac{\sqrt n}{20\sqrt{2}M}.
\]
\end{proposition}

\begin{proof}
For the unnormalized instance \eqref{eq:example}, use $v=\delta$
in the definition of $h$. By \eqref{eq:displacement},
\[
 f(z_K)\ge h(s_K)\ge\frac{\delta n}{20M}-\frac{\delta^2}{2\eta}
 =\left(\frac1{20000}-\frac1{2000000}\right)\frac{n^2}{M^2 K}
 \ge\frac{n^2}{25000M^2 K}.
\]
Also $s_K\le\sqrt{2}\norm{z_K}$. Define
$\widetilde f(z)=f(\sqrt n\,z)/n$ and
$\widetilde z_0=z_0/\sqrt n$. The partial gradients are those of
$f$ at the scaled point divided by $\sqrt n$. This preserves
\eqref{eq:slices} and gives $\widetilde z_k=z_k/\sqrt n$ by induction.
The new initial norm is one. Dividing the value estimate by $n$ and
the distance estimate by $\sqrt n$ proves the two bounds.

To verify the geometric assertions it suffices to work before rescaling.
On a sublevel set of $f$, both $F(x+y)$ and $h((y-x)_e)$ are bounded
above. By \eqref{eq:envelope} and compactness of $\mathcal B$, a bound
on $F(w)$ bounds $w$. Testing $v=\pm\delta$ gives
$h(s)\ge\delta|s|-\delta^2/(2\eta)$, which bounds $|s|$ on sublevel
sets of $h$. The linear map
\[
 (x,y)\longmapsto (x+y,(y-x)_e)
\]
is injective. Indeed, each pair $p_i,q_i$ spans $\mathcal H_i$, so
$X\cap Y=\Span\{e\}$. In the kernel, $x=-y$ belongs to this line and
$(y-x)_e=0$, forcing $x=y=0$. By compactness, the norm of the image
has a positive minimum on the unit sphere. Thus the sublevel sets of
$f$ are bounded. Finally $F(w)=0$ implies $\lambda(w)=0$ and $w=0$,
while $h(s)=0$ implies $s=0$. Injectivity gives uniqueness of the
minimizer.
\end{proof}

Taking $n=\lfloor\log_2 K\rfloor$ in Proposition~\ref{prop:lower}
proves the lower bound in Theorem~\ref{thm:main}, since
$25000M^2=2.5\times10^{12}$. Multiplication by $K$ gives the asserted
divergence. The distance bound also rules out any uniform bound on
the distances of the iterates to a minimizer under our normalization.

\section{A uniform upper bound}\label{sec:upper}

Return to an arbitrary admissible instance. Translate $z_*$ to the
origin and subtract $f(z_*)$ from the objective. We index individual
block steps by $j$, with
\[
 Z_{2k}=(x_k,y_k),\qquad Z_{2k+1}=(x_{k+1},y_k),\qquad
 \Phi_j=f(Z_j),\qquad \Delta_j=\Phi_j-\Phi_{j+1}.
\]
Let $v_j$ be the block of $Z_j$ about to be updated, $d_j$ its
partial gradient, and $r_j$ the gradient in that same block at
$Z_{j+1}$. In the order of the current and next blocks, $Z_j$ has
coordinates $(v_j,v_{j+1})$ and $Z_{j+1}$ has coordinates
$(v_j-d_j,v_{j+1})$. The corresponding gradients at $Z_{j+1}$ are
$r_j,d_{j+1}$. In particular convexity at $Z_{j+1}$ gives
\begin{equation}\label{eq:convex}
 \Phi_{j+1}\le\ip{r_j}{v_j-d_j}+\ip{d_{j+1}}{v_{j+1}}.
\end{equation}

\begin{lemma}\label{lem:slice}
At each block step,
\begin{equation}\label{eq:descent}
 \Delta_j\ge\tfrac12(\norm{d_j}^2+\norm{r_j}^2),
 \qquad \ip{d_j}{r_j}\ge\norm{r_j}^2.
\end{equation}
\end{lemma}

\begin{proof}
For a convex differentiable $\psi$ with $1$-Lipschitz gradient,
apply the unit-step decrease from \eqref{eq:model} at $u$ to the
function $w\mapsto\psi(w)-\ip{\nabla\psi(v)}{w}$, which is minimized
at $v$. This gives
\[
 \psi(u)-\psi(v)-\ip{\nabla\psi(v)}{u-v}
 \ge\tfrac12\norm{\nabla\psi(u)-\nabla\psi(v)}^2.
\]
Adding the inequality with $u,v$ exchanged yields
\[
 \ip{\nabla\psi(u)-\nabla\psi(v)}{u-v}
 \ge\norm{\nabla\psi(u)-\nabla\psi(v)}^2.
\]
Apply these inequalities to the active slice with $u=v_j$ and
$v=v_j-d_j$. The first gives
$\Delta_j\ge\ip{r_j}{d_j}+\norm{d_j-r_j}^2/2$, and the second gives
$\ip{d_j-r_j}{d_j}\ge\norm{d_j-r_j}^2$. Expanding both proves
\eqref{eq:descent}.
\end{proof}

The term involving $d_{j+1}$ in \eqref{eq:convex} suggests including
the inner product of the current block and its gradient in the
Lyapunov function. Set
\[
 \alpha=\sqrt{2},\qquad c=\sqrt{2}(2-\alpha),\qquad
 \mathcal E_j=\norm{Z_j}^2-\alpha\ip{d_j}{v_j}+6\Phi_j.
\]
By \eqref{eq:descent}, $\norm{d_j}^2\le2\Phi_j$, so completing the
square gives
\begin{equation}\label{eq:positive}
 \mathcal E_j\ge
 \norm{v_j-\alpha d_j/2}^2+\norm{v_{j+1}}^2 .
\end{equation}

\begin{lemma}\label{lem:pair}
With $D=\Phi_j-\Phi_{j+2}$, we have
\begin{equation}\label{eq:pair}
 \mathcal E_{j+2}-\mathcal E_j
 \le -2\alpha\Phi_{j+2}+c\sqrt{D\mathcal E_j}-3D .
\end{equation}
\end{lemma}

\begin{proof}
Put $a_j=(\alpha-2)d_j+\alpha r_j$. Since $\alpha-2<0$,
Lemma~\ref{lem:slice} gives
\begin{align*}
 \norm{a_j}^2
 &\le (2-\alpha)^2\norm{d_j}^2
      +(3\alpha^2-4\alpha)\norm{r_j}^2\\
 &\le c^2\Delta_j .
\end{align*}
The choice of $\alpha$ makes the two coefficients equal, since
$3\alpha^2-4\alpha=(2-\alpha)^2$. Substituting
$\norm{Z_{j+1}}^2-\norm{Z_j}^2=\norm{d_j}^2-2\ip{d_j}{v_j}$
and using \eqref{eq:convex} yields
\begin{equation}\label{eq:one}
 \mathcal E_{j+1}-\mathcal E_j
 \le -\alpha\Phi_{j+1}+\ip{a_j}{v_j}+\norm{d_j}^2
     -\alpha\ip{r_j}{d_j}-6\Delta_j.
\end{equation}

Add \eqref{eq:one} at $j$ and $j+1$. The two inner products with
the block variables can now be estimated together. By
Cauchy--Schwarz in the product space and \eqref{eq:positive},
\begin{align*}
 \ip{a_j}{v_j-\alpha d_j/2}+\ip{a_{j+1}}{v_{j+1}}
 &\le \sqrt{\norm{a_j}^2+\norm{a_{j+1}}^2}\sqrt{\mathcal E_j}\\
 &\le c\sqrt{D\mathcal E_j}.
\end{align*}
The remaining inner product satisfies
\[
 \tfrac{\alpha}{2}\ip{a_j}{d_j}
 \le\tfrac{\alpha}{2}c\sqrt{\Delta_j}\sqrt{2\Delta_j}
 =c\Delta_j .
\]
The two squared gradient norms sum to at most $2D$, and both terms
of the form $-\alpha\ip{r_j}{d_j}$ are nonpositive. Since
$\Phi_{j+1}\ge\Phi_{j+2}$ and $c<1$, the coefficient of $D$ after
these estimates is at most $-6+2+c\le-3$, proving \eqref{eq:pair}.
\end{proof}

\begin{proof}[Proof of the upper bound in Theorem~\ref{thm:main}]
Define
\[
 J_k=\mathcal E_{2k}+3k\Phi_{2k}.
\]
The weight $3k$ allows the two terms in the next estimate to share
a coefficient, because $c^2/4=3-2\alpha$. For $k\ge1$ put
$D=\Phi_{2k}-\Phi_{2k+2}$. Applying Lemma~\ref{lem:pair}, discarding
$-3D$ and then completing the square in $\sqrt D$ gives
\begin{align*}
 J_{k+1}-J_k
 &\le (3-2\alpha)\Phi_{2k+2}+c\sqrt{D\mathcal E_{2k}}-3kD\\
 &\le (3-2\alpha)\Phi_{2k}+\frac{c^2}{12k}\mathcal E_{2k}
 =\frac{3-2\alpha}{3k}J_k.
\end{align*}

For the initial estimate, convexity and the slice upper models
\eqref{eq:model} at the origin imply
\[
 \Phi_0\le\tfrac12 f(2x_0,0)+\tfrac12 f(0,2y_0)
 \le\norm{Z_0}^2\le1 .
\]
Thus $\norm{d_0}\le\sqrt{2}$ and $\mathcal E_0\le1+2+6=9$.
Applying \eqref{eq:pair} at $j=0$ with $D\le1$ gives
$J_1\le 9+3c+3\le15$. Set $\beta=(3-2\alpha)/3\in(0,1)$.
Using \eqref{eq:positive} and iterating the recurrence, we obtain
\[
 3K\Phi_{2K}\le J_K
 \le 15\prod_{k=1}^{K-1}\left(1+\frac{\beta}{k}\right)
 \le 15\exp\bigl(\beta(1+\log K)\bigr)
 \le 15\exp(1)K^\beta.
\]
Here the empty product for $K=1$ is one. Division by $3K$ and
$\beta-1=-2\sqrt{2}/3$ yield the claimed bound uniformly over all
admissible instances.
\end{proof}

\section{Discussion and open problems}\label{sec:discussion}

The lower and upper bounds leave the precise order of $W_K$ open.
In particular, it is unknown whether $W_K=O((\log K)/K)$ or whether
an instance can force faster growth of $K W_K$ than the logarithmic
growth proved here. In the lower bound, disjoint intervals of lengths
comparable to $2^i$ allow each plane to contribute a fixed amount
before normalization. The upper bound controls the change of distance
through the objective decrease over one cycle. It does not distinguish
between contributions that occur on different time scales.

The role of dimension can be stated separately. Let $W_K(d)$ denote
the supremum with both blocks of dimension $d$. For every fixed
$d\ge2$, taking $n=d-1$ in Proposition~\ref{prop:lower} gives
\[
 \liminf_{K\to\infty}K W_K(d)
 \ge \frac{d-1}{2.5\times10^{12}} .
\]
Thus any bound of the form $W_K(d)\le C(d)/K$ for all sufficiently
large $K$ would require a constant growing at least linearly with
$d$. Whether such a bound holds for every fixed $d$ remains open.
The examples have bounded sublevel sets individually, but their
normalized final distances grow without bound as $n$ increases.
This explains why estimates that retain a sublevel-set radius are
compatible with Theorem~\ref{thm:main}.

\bibliographystyle{plain}
\bibliography{refs}
\end{document}